%% file: A1.tex
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={The two lowest spanning-tree counts in regular graphs near multiples of twice the degree},pdfauthor={Robert Barritz}}
\input{glyphtounicode}\pdfgentounicode=1
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\tauG}{\tau(G)}
\newcommand{\OBlock}{\mathsf O}
\newcommand{\DOne}{\mathsf D_1}
\newcommand{\DTwo}{\mathsf D_2}

\usepackage{aimr-frontmatter}
\PaperTitle{The two lowest spanning-tree counts in regular graphs near multiples of twice the degree}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{18 December 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
Let \(d\ge10^6\), \(h\ge2\) and \(1\le r\le h\), with
\(2000r(2\log d+3)\le d\). For connected simple \(d\)-regular graphs on
\(2dh+2r\) vertices, we determine the two smallest distinct spanning-tree
counts in each of the bipartite and the bridgeless triangle-free classes.
The equality graphs coincide in the two classes. They are rings of three
explicit two-port blocks. The minimum uses one adjacent-port block for
each extra vertex pair, and the second value changes exactly one of these
blocks to the nonadjacent-port type. We classify these graphs up to
isomorphism and give the number of classes at each value, including rings
of two blocks.
\end{abstract}

\PaperFullLeanAssuranceStatus{
The proof represents finite graphs by lists of vertices and edge
occurrences. Its hypotheses are those stated in the abstract and
Theorem~1. The earlier Lean source checks carry to this edition
because the proof inputs are identical. No new Lean execution was
performed for Version~1; this edition repeats the replay input checks.
The extensions discussed below remain open.
Independent AI reviewers examined earlier editions. No qualified human mathematical
examination has been documented.}

\section{The two values and their equality graphs}

The problem of minimizing the number of spanning trees in connected
regular graphs goes back to a question of Sarnak studied by Alon
\cite{alon}. Alon used a cyclic chain of dense nearly regular pieces to
give asymptotically small counts. In the bipartite and triangle-free
settings considered here, the corresponding dense piece is a complete
bipartite graph with one edge missing. The issue at orders just above a
multiple of twice the degree is where the extra vertices belong and how
their presence changes the first two values. Minimization in the larger
class of loopless regular multigraphs has different extremal structures
\cite{psy}. Recent exact enumerations for prescribed chains and rings
of complete-graph-based blocks concern a different class \cite{cg}.

Let \(\tau(X)\) be the number of spanning trees of \(X\). All logarithms
are natural. A block has two distinguished vertices, called ports, of
degree \(d-1\). All its other vertices have degree \(d\). Use the
following three bipartite blocks.
\begin{itemize}
\item \(\OBlock\) is \(K_{d,d}\) with one edge removed. The ends of the
  removed edge are the ports.
\item \(\DOne\) has shores indexed by \(0,\ldots,d\). In \(K_{d+1,d+1}\),
  remove the diagonal and the edge \(L_0R_1\). The ports are \(L_0,R_1\).
\item \(\DTwo\) has the same shore sizes as \(\DOne\). Remove
  \(L_0R_1,L_0R_2,L_1R_0,L_2R_0\) and \(L_iR_i\) for \(3\le i\le d\).
  Its ports \(L_0,R_0\) are adjacent.
\end{itemize}
Given a cyclic word of length \(h\ge2\) in these blocks, take disjoint
copies and join the right port of each copy to the left port of the next.
The two links when \(h=2\) have distinct physical endpoints.

For a block \(X\) with ports \(u,v\), put \(B_X=\tau(X)\) and
\(A_X=\tau(X+uv)\), where \(uv\) is a new edge occurrence even when the
ports are already adjacent. Define
\[
 P=d^{2d-4}(d-1)^2,\qquad
 \gamma=\frac{d^2}{(d-1)^2},\qquad T=(d^2-1)^{d-3}.
\]
The subscripts \(1,2\) on \(A_i,B_i\) refer to \(\DOne,\DTwo\), respectively.
Their values are
\begin{align}
 B_1&=\frac{(d^2-d-1)(d^2-1)^d}{(d+1)^2},
 & A_1&=\frac{d(d^2-1)^d}{d+1},\notag\\
 B_2&=d^2(d-2)(d^3-d^2-d+2)T,
 & A_2&=d^3(d-2)(d-1)(d+2)T.                         \label{eq:price}
\end{align}
Write \(g_i=A_i/B_i\). For reflection counts use
\[
 C(f,p;s)=[z^s](1+z)^f(1+z^2)^p.
\]

\begin{theorem}\label{thm:main}
Let \(d,h,r\) be integers with
\[
  d\ge10^6,\qquad h\ge2,\qquad 1\le r\le h,\qquad
  2000r(2\log d+3)\le d .
\]
Among finite simple connected \(d\)-regular graphs on \(2dh+2r\)
vertices, restrict to either the bipartite class or the bridgeless
triangle-free class. In each class the two smallest distinct spanning-tree
counts, in increasing order, are
\begin{align}
 L_0&=P^{h-r}B_2^r\big((h-r)\gamma+rg_2\big), \label{eq:level0}\\
 L_1&=P^{h-r}B_2^{r-1}B_1
        \big((h-r)\gamma+(r-1)g_2+g_1\big). \label{eq:level1}
\end{align}
At \(L_0\) the graphs are exactly the rings of \(h-r\) copies of
\(\OBlock\) and \(r\) copies of \(\DTwo\). At \(L_1\) they are exactly
the same rings with one \(\DTwo\) replaced by \(\DOne\). Every indicated
cyclic word gives a graph in the intersection of the two classes.
Within either level, two rings are isomorphic if and only if their words
differ by a rotation or reversal.

The numbers of isomorphism classes at \(L_0\) and \(L_1\), in either
graph class, are respectively
\begin{equation}\label{eq:c0}
 \frac1{2h}\left[
 \sum_{t\mid\gcd(h,r)}\varphi(t)\binom{h/t}{r/t}
 +\begin{cases}
     h\,C(1,(h-1)/2;r),& h\text{ odd},\\
     (h/2)\big(C(2,(h-2)/2;r)+C(0,h/2;r)\big),& h\text{ even}
   \end{cases}\right]
\end{equation}
and, with \(f=1\) for even \(h\) and \(f=0\) for odd \(h\),
\begin{equation}\label{eq:c1}
 \frac12\left(\binom{h-1}{r-1}
            +C\big(f,(h-1-f)/2;r-1\big)\right).
\end{equation}
For \(h=2\) each value has one class for either allowed \(r\).
\end{theorem}

In particular, one extra vertex pair gives one class at each value. With
two extra pairs, the minimum has \(\lfloor h/2\rfloor\) classes, given by
the shorter distance between the two \(\DTwo\) blocks. If \(d\) is even,
every cut in a \(d\)-regular graph has even size, so the bridgeless
triangle-free result covers every connected triangle-free competitor.

The proof starts with the exact count for a ring and uses the
second candidate value as a ceiling \eqref{eq:cheap} for arbitrary
competitors. We split a competitor at small cuts. The two main estimates are
\eqref{eq:local} and \eqref{eq:block-gap}. The first uses the indexed
gap \eqref{eq:indexed-gap} to control the loss from eigenvalues near
one and charge each terminal piece according to its size and deficit.
The quotient tree count in \eqref{eq:lift} offsets the charges for
excess exterior degree. The ceiling then forces the quotient to be a
cycle. The two-deficit estimate
\eqref{eq:small-local} then fixes the number of pieces and extra pairs.
The second main estimate combines a product gain and a port-closure
bound to exclude larger blocks, leaving the two compositions in the
theorem. The final count uses the
rotation and reflection action on these compositions.

\section{Spanning trees of a ring}

A tree of a ring either omits one link and uses a tree of each block, or
uses all links and splits one block into two trees, one containing each
port. Every internal forest component must meet a port, and contraction
of the blocks shows that at most one link can be omitted. If all links
are used, the tree edge count gives exactly one extra internal component.
Deleting the distinguished edge from a tree containing it in \(X+uv\)
gives exactly the \(A_X-B_X\) two-forests separating the ports. Counting
the two possibilities gives
\begin{equation}\label{eq:ring}
  \tau(\text{ring})=\left(\prod_X B_X\right)\sum_X\frac{A_X}{B_X},
\end{equation}
where the product and sum run over block occurrences. Contraction keeps
the two link occurrences when \(h=2\).

In \(K_{d,d}\) the matrix--tree theorem gives \(d^{2d-2}\) spanning
trees. By edge transitivity a given edge occurs in the fraction
\((2d-1)/d^2\) of them. Hence \(B_{\OBlock}=P\) and
\(A_{\OBlock}/B_{\OBlock}=\gamma\). For the crown on shores of size
\(d+1\), the nonzero Laplacian eigenvalues are \(2d\) once and \(d-1,d+1\)
each \(d\) times. This gives \(A_1\), in agreement with the crown
evaluation in \cite{gyz}. The fraction of trees containing a given
edge is \((2d+1)/(d(d+1))\), which gives \(B_1\).

For \(\DTwo\) let \(U\) be the symmetric biadjacency matrix and \(D\) the
diagonal degree matrix. The Laplacian splits into \(D-U\) and \(D+U\).
The difference on indices \(1,2\) has eigenvalue \(d\) in both sectors.
The sum-zero vectors on indices \(3,\ldots,d\) have eigenvalues \(d+1\)
and \(d-1\), respectively, each with multiplicity \(d-3\). On the
three groups \(\{0\},\{1,2\},\{3,\ldots,d\}\), let \(\nu=d-2\). The
matrices on group-constant vectors are
\[
 M_-=\begin{pmatrix}\nu&0&-\nu\\0&\nu&-\nu\\-1&-2&3\end{pmatrix},
 \qquad
 M_+=\begin{pmatrix}d&0&\nu\\0&d+2&\nu\\1&2&2d-3\end{pmatrix}.
\]
The sum of the principal two-row minors of \(M_-\) is \(\nu(d+1)\),
and \(\det M_+=2(d^3-d^2-d+2)\). Adding the distinguished port edge
increases the first diagonal entry of \(M_+\) by two, with cofactor
\(2d^2-d-2\), and leaves \(M_-\) fixed. Dividing the nonzero-eigenvalue
product by \(2(d+1)\) gives \(B_2,A_2\) in \eqref{eq:price}. The
auxiliary parallel edge enters only this local calculation.
For the open counts, \(B_1\) is a specialization of Gong, Yan and
Li's formula for bipartite complements \cite[Theorem~3.1]{gyl}, using
the missing graph \(P_4\sqcup(d-1)K_{1,1}\).
Their formula for a union of bicliques \cite[Theorem~4.1]{gyl} gives
\(B_2\) from \(K_{1,2}\sqcup K_{2,1}\sqcup(d-2)K_{1,1}\).
The calculations above also give the counts after restoring the port
edge, including the extra parallel occurrence for \(\DTwo\).

\section{Reduction to a cycle of balanced pieces}\label{sec:global}

A regular bipartite competitor is bridgeless. If \(e\) were a bridge,
let \(U,W\) be the two colour classes in one component of \(G-e\).
Summing the degrees in \(G\) over \(U\) and over \(W\) counts the same
internal edges, and \(e\) contributes to just one sum. The difference
would be \(d(|U|-|W|)=\pm1\), impossible for \(d\ge2\).
We may therefore work throughout with a bridgeless triangle-free graph. Define
\[
 b=P^{1/(2d)},\qquad z(X)=\tau(X)b^{-|V(X)|},\qquad
 m=\left\lfloor(2d+6)/7\right\rfloor,\qquad a_*=7m/16 .
\]
An ordinary block has \(2d\) vertices and tree count \(P=b^{2d}\),
so \(z(\OBlock)=1\). This scale makes its logarithmic cost zero and
permits comparisons at fixed total order. Use the ambient degree
\(d\) in \(b\), including for pieces with smaller internal degrees. The explicit estimates on the block counts give
\begin{equation}\label{eq:cheap}
  \tauG\le L_1 \quad\Longrightarrow\quad
  \log z(G)\le \log h+0.0005 .
\end{equation}
To prove \eqref{eq:cheap}, set \(x=1/d\). Directly from
\eqref{eq:price},
\[
 \frac{B_1}{Pd^2}=(1-x-x^2)(1-x^2)^{d-2}<1,
 \qquad B_1-B_2=(d^2-d+1)T>0.
\]
Hence \(B_i\le Pd^2\) for \(i=1,2\). The denominators of \(\gamma,g_1,g_2\) in terms
of \(x\) are \((1-x)^2\), \(1-x-x^2\) and \(1-x-x^2+2x^3\).
Each ratio is at most \(1+2.1x\). Indeed, multiplying that upper bound
by the respective denominator and subtracting the numerator gives
\[
 x(0.1-3.2x+2.1x^2),\qquad
 x(0.1-3.1x-2.1x^2),\qquad
 x(0.1-1.1x-0.1x^2+4.2x^3).
\]
These are positive for \(0<x\le10^{-6}\).
Since \(b^{2d}=P\), the second value in \eqref{eq:level1} satisfies
\[
 L_1 b^{-2dh-2r}
 = \frac{B_2^{r-1}B_1}{P^r}\,b^{-2r}
      \bigl((h-r)\gamma+(r-1)g_2+g_1\bigr).
\]
The final sum is at most \(h(1+2.1x)\). Inserting \(B_i\le Pd^2\)
and \(P=d^{2d-4}(d-1)^2\) gives, whenever \(\tauG\le L_1\),
\begin{align*}
 \frac{z(G)}h&\le (d^2/b^2)^r(1+2.1/d),\\
 \log z(G)-\log h&\le \frac{r(2\log d-2\log(1-1/d))+2.1}{d}
 \le\frac{r(2\log d+3)}{d}\le0.0005 .
\end{align*}
The middle inequality uses \(-\log(1-1/d)\le1/(d-1)\),
\(r\ge1\), and \(2.1+2/(d-1)<3\).
The formal statement is identified in the theorem audit.

\subsection{The local bounds used in the reduction}\label{sec:local}

Recursively split a vertex set at a nontrivial cut of size strictly
less than \(a_*\), working in the induced graph at each step. The terminal
pieces have every nontrivial cut at least \(a_*\), and \(a_*\ge d/8\).
For a piece \(X\) of order \(s\), define its deficit and size variables
by \(k=ds-2|E(X)|,\ \beta=s/d,\ w=\max(1,\beta/2)\).
For \(s\ge2\) the local bound used here is
\begin{equation}\label{eq:local}
 \log z(X)\;\ge\;
 \log w+0.013(\beta-2)_+ +\beta/d-2.388 k/d .
\end{equation}
The bound assumes \(d\ge10^6\), simplicity, triangle-freeness, maximum
degree at most \(d\), and all nontrivial cuts at least \(d/8\).
To prove the local estimate, write \(N=D^{-1/2} A D^{-1/2}\) for normalized adjacency,
\(1=\lambda_0>\lambda_1\ge\cdots\ge\lambda_{s-1}\ge-1\) for its
eigenvalues, \(\delta_v=d_X(v)\), and \(\mathrm{vol}(X)=\sum_v\delta_v\).
For \(I-N\), the unit null vector has entries
\(\sqrt{\delta_v/\mathrm{vol}(X)}\). Its principal cofactor at \(v\)
is the squared entry of this null vector times the product of the
nonzero eigenvalues. On the other hand, scaling the ordinary
Laplacian cofactor gives that same cofactor as
\(\tau(X)/\prod_{w\ne v}\delta_w\). Equating them yields
\[
 \tau(X)=\frac{\prod_v\delta_v}{\mathrm{vol}(X)}
          \prod_{i=1}^{s-1}(1-\lambda_i).
\]
With \(f(u)=-\log(1-u)-u\), taking logarithms gives
\[
 s\log d-\log\tau(X)=
 \sum_v\log(d/\delta_v)+\log\mathrm{vol}(X)-1+\sum_{i=1}^{s-1} f(\lambda_i).
\]
The term \(-1\) is the sum of the nonprincipal eigenvalues.
The degree chord and trace bounds are
\[
 \log(d/\delta_v)\le2.38(d-\delta_v)/d,\qquad
 \beta\le q_2:=\operatorname{tr}(N^2)\le\beta+8k/d^2.
\]
The chord is valid on \([d/8,d]\), the degree interval supplied by
the cut floor and degree cap. Put \(D_v=\sum_{w\sim v}1/\delta_w\).
Counting each reciprocal once per incident edge gives
\(\sum_v D_v=s\). Expanding the trace,
\[
 q_2=\sum_v D_v/\delta_v
    =\frac{s}{d}+\sum_v\frac{d-\delta_v}{d\delta_v}D_v.
\]
Here \(0\le D_v\le8\delta_v/d\) and \(\sum_v(d-\delta_v)=k\),
which give both trace bounds. Triangle-freeness gives
\(\sum_{i\ge1}\lambda_i^3=-1\). Since \(-\lambda_i^3\le\lambda_i^2\),
we also have \(q_2\ge2\).

For nonprincipal eigenvalues close to one, the cut floor gives
\begin{equation*}\tag{G}\label{eq:indexed-gap}
 1-\lambda_i\ge \frac{d\,i^2}{2600s^2}
 \quad (i\ge1,\ \lambda_i\ge0.99999).
\end{equation*}
The proof in Appendix~\ref{app:clipping} selects a degree-mean-zero
vector from the first \(i+1\) modes and compares its edge energy
with a lower bound from clipping the vector into bands. The index
\(i\) counts the dimension after one constraint. The clipping
uses \(m_*=\lfloor2d/7\rfloor\) and its cut floor \(D_*=7m_*/16\).
The recursive splitting parameter \(m=\lceil2d/7\rceil\) instead
gives \(a_*=7m/16\), so \(D_*\le d/8\le a_*\).

Put \(L=\log d\), \(p_L(u)=Lu^2+(L-1)u^3-f(u)\), and
\(R=\sum_{i\ge1}p_L(\lambda_i)-\log\beta\).
The scalar estimate proved in Appendix~\ref{app:scalar} is
\begin{equation*}\tag{S}\label{eq:scalar}
 p_L(u)\ge(\log2+0.6)u^2+0.6u^3
 -\left(\log\frac{e^2}{d^2(1-u)}\right)_+
 \qquad (-1\le u<1).
\end{equation*}
The loss term can be positive only for gaps below \(e^2/d^2\).
The gap bound then controls it by \(2(\log(W/i))_+\), where
\(W=e\sqrt{2600/d}\,\beta\le0.14\beta\).
If \(W\le1\), every loss is zero. For \(W>1\), the function
\(x\mapsto\log(W/x)\) decreases on \([1,W]\), so
\[
 \sum_{i\ge1}\bigl(\log(W/i)\bigr)_+
 \le \log W+\int_1^W\log(W/x)\,dx=W-1.
\]
The total loss is therefore at most \(2(0.14\beta-1)_+\), and
\[
 R\ge(\log2+0.6)(q_2-1)-0.6-2(0.14\beta-1)_+-\log\beta .
\]
For \(\beta\le2\) this is nonnegative by \(q_2\ge2\). For \(\beta\ge2\),
use \(q_2\ge\beta\), \(2(0.14\beta-1)_+\le0.28(\beta-2)\) and
\(2\log(\beta/2)\le\beta-2\). The surplus over \(\log(\beta/2)\)
is at least \((\log2+0.6-0.28-1)(\beta-2)>0.013(\beta-2)\)
when \(\beta>2\).

The moment identities give
\[
 R+\log\beta=Lq_2-2L+1-\sum_{i\ge1}f(\lambda_i).
\]
Substituting this in the matrix--tree identity, using
\(\mathrm{vol}(X)\le d^2\beta\) and the degree and trace bounds, gives
\(s\log d-\log\tau(X)\le\beta L+2.388k/d-R\).
The coefficient \(2.388\) combines the degree chord with the
extra trace charge \(8kL/d^2\le0.008k/d\).
Since \(\log b=(1-1/d)\log d+d^{-1}\log(1-1/d)\) and
\(\log(1-1/d)\le-1/d\), normalization gives
\[
 \log z(X)\ge R+\beta/d-2.388k/d .
\]
The clipping bound (H) gives (G), which bounds the loss in (S).
The resulting \(R\ge\log w+0.013(\beta-2)_+\) above now gives
\eqref{eq:local}.

For \(k=2\), two size ranges establish that the local cost
\(\log z(X)-\log w\) is nonnegative. When \(\beta\ge2.1\),
\eqref{eq:local} already gives a cost greater than \(0.0005\). When \(\beta<2.1\) the minimum degree is at least
\(d-2>2s/5\), so the terminal piece is bipartite. For this implication,
a shortest odd cycle would have length at least five and no chord.
An outside vertex with three or more neighbors on it creates a shorter
odd cycle, since the gaps between consecutive neighbors have size at
least two and at least one gap is odd. The sum of degrees on this
cycle is at most \(2s\), contradicting the minimum degree bound.

If the two shore sizes differ, multiplying their difference by \(d\)
gives the difference of their shore deficits. Its absolute value is at
most two, so the sizes agree. Each shore has deficit one and hence
one port of degree \(d-1\). Every nonport has degree \(d\).
As both shores contain at least \(d-1\ge2\) vertices by the degree floor,
each has a nonport with \(d\) neighbors on the opposite shore. The
common shore size is therefore \(d+j\) for some \(j\ge0\), with the
ports on opposite shores. For \(j=0\) the piece is \(\OBlock\) and has
zero local cost. For \(j\ge1\), the required two-deficit estimate is
\begin{equation}\label{eq:small-local}
 \log z(X)-\log w\;\ge\;(2\log d-6.776)\,j/d .
\end{equation}
The checked proof uses \(q_2\le19/8\), by the trace bound with \(k=2\)
and \(\beta<2.1\). The terms \(\lambda_i^2+\lambda_i^3\) are
nonnegative and sum over the nonprincipal modes to \(q_2-2\le3/8\).
Consequently each \(\lambda_i\le1/2\). On \([-1,1/2]\),
the bound \(f(u)\le u^2+(\log2)u^3\) follows by considering
\(\phi(u)=u^2+(\log2)u^3-f(u)\). We have \(\phi(-1)=\phi(0)=0\) and
\[
 \phi'(u)=\frac{uQ(u)}{1-u},\qquad
 Q(u)=1+(3\log2-2)u-3(\log2)u^2 .
\]
On \([-1,0]\), \(Q\) is increasing since \(3\log2>2\).
At \(u\) with \(Q(u)\le0\), \(\phi\) is nondecreasing from \(-1\)
to \(u\). At \(u\) with \(Q(u)\ge0\), it is nonincreasing from \(u\)
to \(0\). On \([0,1/2]\), \(Q(u)=1-2u+3(\log2)u(1-u)\ge0\)
and \(\phi\) is nondecreasing. Thus \(\phi\ge0\). In the preceding
notation this yields
\(R\ge(L-1)(\beta-2)-\log(\beta/2)\), by \(q_2\ge\beta\).
With the same degree and normalization charges,
\[
 \log z(X)-\log w
 \ge (L-1)(\beta-2)-2\log(\beta/2)+(\beta-4.776)/d
 \ge (L-3.388)(\beta-2).
\]
The last step uses \(2\log(\beta/2)\le\beta-2\) and
\(\beta-2\ge2/d\). Since \(\beta-2=2j/d\), this is
\eqref{eq:small-local}.

\subsection{Paying for the exterior edges}

Contract the terminal pieces to the vertices of a loopless multigraph
\(Q\), retaining each exterior edge occurrence. This makes \(Q\)
connected and bridgeless. Every induced subgraph of \(Q\) on at least
two vertices has a cut of size at most \(a_*\). The first recursive
split that separates its labels has size strictly less than \(a_*\)
before restricting to those labels. Write \(v=|V(Q)|\) and
\(t=|E(Q)|-v+1\). The case \(v=1\) contradicts \eqref{eq:cheap} by
\eqref{eq:local} with \(k=0\) and \(\beta\ge2h\).

For \(v\ge2\), each deficit \(k_i\) equals the exterior degree of
its piece. Thus \(k_i\ge2\) and \(\sum_i(k_i-2)=2(t-1)\).
Choosing a tree in each piece and a tree in \(Q\) gives distinct trees
of \(G\). Write \(L=\log d\) and \(\kappa=\log b/(d-2)\). Then
\[
 d\kappa=L+\frac{L+\log(1-1/d)}{d-2},
 \qquad
 L\le d\kappa\le L+\frac{L}{d-2}<L+0.00002 .
\]
Indeed, \(L\ge13\) and \(\log(1-1/d)\ge-1/(d-1)\). Also
\((\log d)/(d-2)\) decreases on \(d\ge10^6\) and is at most
\(14/(10^6-2)\) there. For a nonsingleton piece, \eqref{eq:local} and the two-deficit bound
give a lower bound of \(\log w_i-(7.2/d)(k_i-2)\) on \(\log z(X_i)\).
Here \(2.388k_i\le7.2(k_i-2)\) for \(k_i\ge3\).
A singleton has \(k_i=d\), \(w_i=1\) and \(\log z(X_i)=-\kappa(d-2)\).
Use \(\rho=\kappa\) in general and \(\rho=7.2/d\) when there are no
singletons. Here \(\kappa\ge7.2/d\). Each \(w_i\ge1\), so their product is
at least their maximum, which is at least their average.
If \(s_i\) is the order of the \(i\)th piece, then
\(\sum_i w_i\ge\sum_i s_i/(2d)=h+r/d\).
Thus \(\prod_i w_i\ge h/v\), and lifting gives
\begin{equation}\label{eq:lift}
  \log z(G)\ge
  \log h+\log\tau(Q)-\log v-2\rho(t-1).
\end{equation}

\smallskip
\noindent\emph{Quotient bounds.}
For the connected bridgeless loopless quotient above with \(v\ge2\)
and \(t\ge2\), the hereditary cut bound \(a_*\) gives, together with
the exchange count,
\[
 \frac{\tau(Q)}{v}\ge\max\{4/3,t/4\},\qquad
 t\,\tau(Q)\ge |E(Q)|\exp\big(\eta(t-1)\big),
 \quad \eta=\frac{\log a_*}{a_*-1}.
\]
Here \(a_*\) is the recursive split threshold. The local spectral
estimate \eqref{eq:local} uses the weaker cut floor \(d/8\le a_*\).
The bounds pay for the term \(2\rho(t-1)\) in \eqref{eq:lift}.

For the first bound, choose a spanning tree and form the binary matrix whose columns record
the tree paths of the chords. Each of the \(N\) ones gives one tree by
a single exchange. Every row and column has a one, by bridgelessness
and looplessness. For a zero in row \(a\) and column \(b\) choose
ones in row \(a\), column \(c\), and row \(e\), column \(b\).
On these rows and columns the submatrix is
\(\left(\begin{smallmatrix}0&1\\1&*\end{smallmatrix}\right)\), of determinant 1 over
\(\mathbb F_2\). To see the resulting exchange, delete its two
tree edges and contract the three components of the remaining
forest. Each chord column gives the crossings of the path between
its endpoints in the original tree. The three nonzero signatures
represent the three pairs of distinct components. Invertibility
gives two distinct nonzero signatures, so the two chords form a tree
on the three contracted vertices. Expanding the forest gives the
two-exchange tree. Its edge set identifies the two removed tree
edges and the two added chord occurrences uniquely, hence also the
minor. Every invertible binary \(2\times2\) matrix has at least two
ones, so each chosen minor accounts for at most two zeros. With
\(p=v-1\), this gives at least
\(1+N+(pt-N)/2\) trees, where \(N\ge\max(p,t)\).
For \(p\ge2,\ t\ge2\) this is at least both \(4v/3\) and \(vt/4\).
For \(p=1\) there are exactly \(1+t\) trees.

For the second bound, start with \(Q\) and recursively choose a
minimum cut of each nonsingleton part. Both shores of a minimum cut
in a connected subgraph are
connected. If a shore had several components, their positive cuts
would partition its crossing edges. Each component would give a
strictly smaller nontrivial cut. Each cut has size \(c\le a_*\).
Starting at the singleton parts, a chosen crossing edge joins the
recursively built trees of the two shores into a tree. Different
choices give different edge sets. The cut sizes satisfy
\(\sum(c-1)=t\), so concavity of \(\log\) gives a bound of
\(\exp(\eta t)\). For any edge \(e\), bridgelessness gives
connectedness of \(Q-e\). Every nontrivial vertex subset retains an
induced cut of size at most \(a_*\), since deleting \(e\) can only
decrease its cut size. Apply a fresh recursive minimum-cut
decomposition to \(Q-e\). Its rank is \(t-1\), so the same bound
applies with that rank. Each tree of \(Q\) omits
exactly \(t\) edges, which gives the second bound above by summing
over the deleted edges. Integer rounding gives \(d/8\le a_*\le(d+3)/8\). Hence
\[
 d\eta\ge\frac{8d}{d+3}(L-\log8)
       \ge8L-8\log8-\frac{24L}{d+3}.
\]
We have \(8\log8<16.64\), and \(L/(d+3)\) is decreasing on this
degree range, so \(24L/(d+3)\le24\cdot14/(10^6+3)<0.000336\).
Using \(d\kappa<L+0.00002\) gives \(d(\eta-2\kappa)>6L-16.66\).
For \(2\le t\le d/100\), a singleton would give
\(d-2\le2(t-1)\), so the first quotient bound gives a charged factor
at least \((4/3)\exp(-0.144)\) in \eqref{eq:lift}, with logarithm
at least \(1/4-0.144=0.106\).
For \(d/100\le t\le d/4\) the first bound gives a factor at least
\((d/400)\exp(-(\log d+0.01)/2)\), using \(d\kappa\le\log d+0.01\).
This factor is at least \(2.5(1-0.005)=2.4875\), whose logarithm
exceeds \(0.0005\).
For \(t\ge d/4\) the deletion bound gives a log factor at least
\((\eta-2\kappa)(t-1)-\log t\). By the preceding estimate its derivative
is at least
\((6L-20.66)/d>0\). At \(t=d/4\) the bound is at least
\[
 (6L-16.66)(1/4-1/d)-L+\log4>3.33,
\]
using \(1/4-1/d\ge0.249999\), \(L\ge13\), and \(\log4>1\).
All three ranges contradict \eqref{eq:cheap}.

It follows that \(t=1\). All exterior degrees are two, and \(Q\) is a
cycle, with a double edge if \(v=2\). Now \(\tau(Q)=v\). The local
costs are nonnegative and sum to at most \(0.0005\), by lifting and
\(\prod_iw_i\ge h/v\). No piece has \(\beta\ge2.1\).
Write \(J=\sum_i j_i\) for the sum of extra pairs. Equation
\eqref{eq:small-local} gives
\[
 J(2\log d-6.776)/d\le0.0005,\qquad dv+J=dh+r .
\]
Thus \(J<d\). The residue budget also gives \(r<d\).
Reducing the order identity modulo \(d\) gives \(J=r\), and then \(v=h\). In each piece, the two exterior
edges meet exactly the two degree-deficient vertices. Orient the cycle
and choose the two colors in each piece so that the incoming port is
left and the outgoing port is right. Every link joins opposite colors,
including the two links when \(v=2\). The cycle therefore gives an
actual ring of balanced two-port pieces.

\section{Excluding larger blocks and identifying the levels}\label{sec:larger-blocks}

A balanced piece with \(j=1\) has a particularly simple bipartite
complement. There are two vertices of degree two, one on each shore,
and all others have degree one. If the centers are adjacent in the
complement, their component is a path on four vertices and the rest is
a matching. This is \(\DOne\). If they are nonadjacent in the
complement, their components are two disjoint two-edge stars and the
rest is a matching. This is \(\DTwo\). The description respects the
two ports. We next show that pieces with \(j\ge2\) cannot occur at or
below \(L_1\).

Write \(x=1/d\), \(S=(h-r)\gamma+rg_2\), and for each piece \(X_i\)
write
\[
 w_i'=\frac{B_{X_i}}{P(B_2/P)^{j_i}},\qquad
 c_i=\frac{A_{X_i}}{B_{X_i}},\qquad
 c_i^{\rm ref}=(1-j_i)\gamma+j_i g_2 .
\]
These reference factors account for replacing each piece with
\(j_i\ge2\) by \(j_i\) copies of \(\DTwo\) and removing \(j_i-1\)
ordinary pieces from the ring as a whole. If \(k\) pieces have
positive \(j_i\), there are \(h-k\) ordinary pieces and
the total excess is \(r-k\). Since \(h\ge r\), there are enough
ordinary pieces for this accounting; it preserves both \(h\) and \(r\).
The ring comparison uses the following bounds for \(2\le j_i\le r\):
\begin{equation}\label{eq:block-gap}
       w_i'\ge1+0.9996x^2,\qquad c_i\ge c_i^{\rm ref}+1.997x^2.
\end{equation}
Here the degree bound and the consequence \(60000r\le d\) of the
residue budget control both estimates.

For a balanced piece of shore size \(d+j\), put \(N(X)=B_X/(Pd^{2j})\).
Its edge count is \(d(d+j)-1\), and its degree product is
\(d^{2(d+j)-2}(d-1)^2\). The normalized adjacency eigenvalues occur
in pairs \(\pm\sigma_\ell\), with leading pair \(\pm1\). The factor
\(1-(-1)=2\) cancels the factor 2 in the volume. Dividing the
normalized matrix--tree identity by \(Pd^{2j}\) gives
\[
 N(X)=\frac{\prod_{\ell\ge2}(1-\sigma_\ell^2)}{1+jx-x^2}.
\]
For the nonprincipal squared sum, set
\(\Delta=1/(d-1)-1/d=x/(d-1)\), and let \(\epsilon\) be 1 if the
ports are adjacent and 0 otherwise. The normalized bipartite
adjacency gives
\[
 \begin{aligned}
 \sum_{\ell\ge2}\sigma_\ell^2
 &=\sum_{uv\in E(X)}\frac{1}{\delta_u\delta_v}-1\\
 &=\frac{d(d+j)-1}{d^2}
       +\frac{2(d-1)\Delta}{d}+\epsilon\Delta^2-1\\
 &=jx+x^2+\frac{\epsilon x^2}{(d-1)^2}.
 \end{aligned}
\]
The two port contributions use the \(d-1\) incidences at each port;
the cross term occurs only on their common edge.
The maximum row and column sums of the missing-edge
matrix are at most \(j+1\), so its operator norm is at most \(j+1\).
Normalization multiplies it on each side by a diagonal matrix of norm
at most \(1/\sqrt{d-1}\). The normalized all-ones term still has rank
one. The second singular value is bounded above by the distance in
operator norm to this rank-one matrix. Thus all nonprincipal
squared singular values are at most \(((j+1)/(d-1))^2\).
Set \(y=jx\) and \(N_*=B_2/(Pd^2)\).
For \(2\le j\le d/60000\), the displayed trace and singular value
bounds give \(\sigma_\ell^2\le2.26y^2\) and
\(\sum_{\ell\ge2}\sigma_\ell^2\le y+x^2+0.000001y^2\).
The latter sum is at most \(1.01y\).
The scalar estimates needed for the product bound are
\[
 \begin{aligned}
 \log(1-\xi)&\ge-(1+3y^2)\xi &&(0\le \xi\le2.26y^2),\\
 \zeta-0.50002\zeta^2&\le\log(1+\zeta)\le \zeta-0.49998\zeta^2 &&(0\le \zeta\le1/60000).
 \end{aligned}
\]
For the first, on \(0\le \xi\le2.26y^2\) the reciprocal is bounded by
\((1-2.26y^2)^{-1}\le1+3y^2\), since \(6.78y^2\le0.74\).
For the second, the lower Taylor bound is \(\zeta-\zeta^2/2\) and the upper
one is \(\zeta-\zeta^2/2+\zeta^3/3\), with \(\zeta/3<0.00002\).
Together they give
\[
 \begin{aligned}
 \log N(X)&\ge-2y+
       \bigl(0.49998(0.999999)^2-0.000052\bigr)y^2,\\
 \log N_*&\le-2x+0.50002x^2 .
 \end{aligned}
\]
For the first line, \(3y^2\sum_{\ell\ge2}\sigma_\ell^2\le0.000051y^2\)
and \(y-x^2\ge0.999999y\). For the second, use
\(\log(1-\xi)\le-\xi\) and the lower bound \(x+x^2\) on the squared
singular-value sum for \(j=1\). Since \(jx^2\le y^2/2\), subtraction
gives \(\log(N(X)/N_*^j)\ge0.2499y^2\). Exponentiation gives
\(N(X)/N_*^j>1+0.2499y^2\), and \(j\ge2\) yields the first bound
in \eqref{eq:block-gap}.

For the closure comparison, \(c_i=1+R_{\rm eff}\) between the ports
before the addition. Equivalently its excess over one is the determinant
gain of the grounded Laplacian divided by its determinant.
By the Dirichlet principle the minimum energy at unit port voltage
difference is the effective conductance. The reciprocal energy of a
test voltage is therefore a lower bound for \(R_{\rm eff}\). The midpoint
voltage gives \(R_{\rm eff}\ge 2/(d-1)\) for nonadjacent ports.
For adjacent ports a test with two interior voltages, one on each
shore, improves the midpoint estimate. Put \(4d-2\) at port \(u\)
and \(0\) at port \(v\). The interior voltages on the shores of \(u\)
and \(v\) are \(2d-2\) and \(2d\), respectively. The port edge,
the \(d-2\) edges from each port to the opposite interior, and the
\(d^2+dj-2d+2\) edges between interiors give the energy
\[
 E_{\mathrm{test}}=(4d-2)^2+2(d-2)(2d-2)^2
                    +4(d^2+dj-2d+2)
                  =8d^3-12d^2+16d-4+4dj .
\]
Only the edge counts enter. This gives
\(R_{\rm eff}\ge(4d-2)^2/E_{\mathrm{test}}\) in the adjacent case.
For adjacent ports substitute \(4dj\le d^2/15000\) in the energy.
After clearing the positive denominator, the lower bound
\(2/d+0.999/d^2\) for \(R_{\rm eff}\) follows from
\[
 \frac{59}{7500}d^3-\frac{80060333}{5000000}d^2
 -\frac{998}{125}d+\frac{999}{250}>0.
\]
For \(d\ge10^6\) the cubic term dominates the two negative terms.
The nonadjacent bound \(2/(d-1)\) also exceeds \(2/d+0.999/d^2\).
Thus \(c_i\ge1+2x+0.999x^2\) in both cases.
The formula \(\gamma=(1-x)^{-2}\) gives
\(\gamma\ge1+2x+3x^2\).
For \(g_2\), multiply \(1+2x+1.001x^2\) by
\(1-x-x^2+2x^3\) and subtract \(1+x-2x^2\).
The result is \(x^2(0.001-1.001x+2.999x^2+2.002x^3)>0\), so
\(g_2\le1+2x+1.001x^2\). Since \(1-j\le0\), these bounds imply
\(c_i^{\rm ref}\le1+2x+(3-1.999j)x^2\le1+2x-0.998x^2\).
Subtracting gives the second bound in \eqref{eq:block-gap}.

For \(j_i=0,1\), the exact block counts give \(w_i'\ge1,\ c_i\ge c_i^{\rm ref}\).
Indeed
\[
 B_1-B_2=(d^2-d+1)T,\qquad A_1-A_2=d(d-1)(2d^2+1)T,
\]
and the exact ratios give
\[
 \begin{aligned}
 g_1-g_2&=\frac{2x^2}{(1-x-x^2)(1-x-x^2+2x^3)},\\
 B_1/B_2-1&=\frac{x^4(1-x+x^2)}{(1-2x)(1-x-x^2+2x^3)} .
 \end{aligned}
\]
Every denominator factor is at least \(1-3x\). For \(x\le10^{-6}\),
the second difference is at most \(x^4/(1-3x)^2<0.001x^2\), and
the first is at most \(2.01x^2\). Both are positive.
Since \(J=r\) and \(v=h\), we have \(\sum_i c_i^{\rm ref}=S\ge1\), because \(\gamma,g_2>1\).
If any \(j_i\ge2\), then \eqref{eq:block-gap} and \eqref{eq:ring}
give the following lower bound on the ring count after dividing
by \(P^{h-r}B_2^r\)
\[
 \Big(\prod_i w_i'\Big)\sum_i c_i
 \ \ge\ (1+0.9996x^2)(S+1.997x^2)
 \ >\ (1+0.001x^2)(S+2.01x^2).
\]
The product gain pays for the \(0.013x^2\) gap between the two
sum bounds. In the strict comparison the coefficient of \(x^2\)
in the difference is \(0.9986S-0.013>0\), and the coefficient of
\(x^4\) is positive. The last expression bounds
\(L_1/(P^{h-r}B_2^r)\) above, by
\(B_1/B_2\le1+0.001x^2\) and \(g_1-g_2\le2.01x^2\).
Thus every low-count ring has \(j_i\le1\) for all \(i\).

There are exactly \(h-r\) ordinary positions and \(r\) special
positions. The product and the sum in \eqref{eq:ring} strictly increase
when one \(\DTwo\) is changed to \(\DOne\). Therefore the count is
\(L_0\) or \(L_1\) exactly at the stated compositions, and no other
count at or below \(L_1\) is possible. Conversely every indicated
word can be assembled. Each block is connected and each internal
nontrivial cut has size greater than two. In fact, if the smaller
side has \(\ell\le d+1\) vertices, its cut has size at least
\(\ell(d-1-\ell/2)>2\) by the degree sum and bipartiteness.
The links lie on a cycle through the blocks. This proves
bridgelessness. Simplicity follows from disjoint block vertex sets
and distinct link endpoints. The links restore the missing degree
at each port and cross the common bipartite coloring, proving
regularity and bipartiteness.

\section{Isomorphism and the class counts}

The block partition is intrinsic to a ring. A cut with at most two
edges cannot split a block, and each block can be isolated by its
two links. Thus two vertices belong to the same block precisely when
no cut of size at most two separates them. Each block is identified
by its size and, for a special block, by whether its two ports are
adjacent. For \(h\ge3\), an isomorphism therefore induces a rotation
or reversal of the cycle of blocks. When \(h=2\), the induced
permutation is the identity or the interchange of the two blocks,
both of which occur in the action on two positions. In the opposite
direction, each block admits a port swap. For \(\OBlock\) and
\(\DTwo\), swap the shores with matching indices. For \(\DOne\),
also interchange the indices 0 and 1. Hence each word equivalence
lifts to a graph isomorphism, including the two-link case.

At \(L_0\) the positions of \(\DTwo\) form an \(r\)-element subset of
\(\mathbb Z/h\mathbb Z\). For the dihedral action, a translation of
order \(t\) has \(h/t\) cycles, each of size \(t\). Its invariant
subsets choose \(r/t\) of these cycles and exist only for \(t\mid r\).
There are \(\varphi(t)\) translations of order \(t\). A reflection
\(y\mapsto a-y\) fixes the solutions of \(2y=a\). In odd length each
reflection has one fixed point. In even length half have two fixed
points and half have none. Every position outside the fixed points
belongs to a pair. Selecting entire cycles of a reflection gives
\(C(f,p;r)\), where \(f\) counts the fixed points and \(p\) the pairs.
Burnside's lemma now gives \eqref{eq:c0}.

At \(L_1\) rotate the unique \(\DOne\) to zero. Reflection \(y\mapsto-y\)
is the only remaining action besides the identity. Choose \(r-1\)
positions among the \(h-1\) nonzero positions for the other special
blocks. The reflection fixes precisely one such position for even
\(h\), and none for odd \(h\). Averaging the identity and reflection
fixed counts gives \eqref{eq:c1}. For \(h=2\) the abstract dihedral
group still has four elements even though it induces only two
permutations, and the anchored reflection acts trivially. Both formulas
then give one class at each level for \(r=1,2\).

\section{Scope, further extensions, and assurance}

\paragraph{Scope and further directions.}
The theorem requires positive residue and at least two blocks. The
residue budget is sufficient for the proof. The threshold on \(d\)
and the possible size of the residue range remain open to improvement.
A separate exact computational illustration outside the theorem's
hypotheses, at \(d=3,h=3,r=1\), is recorded with its certificate in
the companion. For odd \(d\), a possible extension is to triangle-free graphs with
bridges, since the quotient argument uses bridgelessness. Alon's
asymptotic ring construction and the crown calculation are prior
ingredients. The results here concern the exact two levels, their
global equality classification, and the resulting class census in the
stated range. The clipping estimate in Appendix~\ref{app:clipping}
is usable whenever a simple graph has an absolute cut floor. In
\eqref{eq:indexed-gap} it converts a localized coordinate of a
low-energy vector into an indexed spectral bound. On other dense
pieces the same step can be paired with the appropriate degree cap
and moment estimates.

\paragraph{Research standard, status and verification.}
This edition uses Robert Barritz's own AI Assisted Mathematical
Research Public Release Standard (AIM-R), v2.6 editorial edition 2
\cite{aimr}. The exposition follows the author's organization and
readability guide \cite{readability}. The companion maps each result
and its hypotheses to the checked Lean statements in the finite-list
model. It explains the correspondence with ordinary finite graphs.

The companion records the project-source and linked replay checks,
their pinned inputs, and their transitive axiom reports. An independent
AI reviewer of Revision~7 completed a source replay on Linux from
the pinned package checkouts, reporting agreement with all four audit
outputs and all 224 project object hashes. The proof sources and
theorem are unchanged in this edition, which repeats the input
preflight checks for the earlier source replays. The companion records the
separate Windows and Linux execution routes and their limits.
The written clipping argument uses real coarea. Its formal counterpart
counts integer thresholds and takes a weighted mean-zero limit.
The quotient comparison and block evaluations also use different
derivations in Lean, with the same resulting bounds and counts.

\paragraph{AI assistance and actual human assessment.}
GPT-6.3 Astra Pro identified the adjacent-port block and established
the two candidate levels at residue two in the preceding research
return. Codex extended the uniform argument, developed and checked
Lean proof links, and prepared this edition.
Claude (Anthropic) and ChatGPT (OpenAI) performed whole-paper and
blind reviews of a preliminary private candidate. Claude reviewed
Revisions~1 and~4; ChatGPT reviewed the local spectral proof in
Revision~2 and the exact Revision~6 candidate. Claude Opus 5.5
(Anthropic), in a fresh session, supplied a blind review of Revision~7
and completed the independent Linux Lean replay. ChatGPT GPT-6.2
(OpenAI) reviewed Revisions~7 and~9 in separate fresh sessions,
reconstructing the mathematics and checking selected computations and
formal interfaces without running Lean. It reported seeing the companion
filenames before each of those initial PDF assessments. In another
fresh session, GPT-6.2 reviewed Revision~10, recording its PDF-only
assessment before inspecting the companion. It independently reconstructed
the principal arguments, checked exact examples and formal interfaces,
and found no mathematical error. It did not execute Lean.
A further fresh GPT-6.2 session reviewed the preceding Version~1
files, reconstructing the principal arguments and checking examples
and formal interfaces without executing Lean. Its initial PDF-only
assessment preceded access to the companion. The original PDF
member hash was confirmed afterward because the exported working
copy differed; the reviewer reported identical page content and
renders. No mathematical error was identified.
The development tools and ChatGPT reviews share the OpenAI provider, and the Claude reviews share
a model family. The companion records their precise scopes. No qualified
human mathematical examination is recorded.

\paragraph{Tools and computational resources.}
The proof uses Lean 4.19.0 and pinned Mathlib dependencies. Finite graphs
are encoded by lists of vertices and undirected edge occurrences.
The occurrence convention governs both the two-block quotient and the
auxiliary edge in the \(\DTwo\) calculation. No finite search over the
degree or order parameter is needed for Theorem~\ref{thm:main}.

\paragraph{Reproducibility and supporting material.}
The companion archive \emph{The two lowest spanning-tree counts in
regular graphs - Version~1 - Support.zip} contains the manuscript
and Lean sources. The version DOI
\texttt{10.5281/zenodo.25335748} identifies this edition and its
companion archive.
The \href{https://doi.org/10.5281/zenodo.25335748}{\mbox{Lean theorem and hypothesis map}}
is in \texttt{THEOREM-AUDIT.md}.
The \href{https://doi.org/10.5281/zenodo.25335748}{\mbox{Lean rebuild instructions}} are in
\texttt{README.md}, with \texttt{replay.py} as the entry point.
The Verification and Reproducibility Report, including the coverage
and execution records, is in \texttt{VERIFICATION-REPORT.md}.

\paragraph{Reuse and declarations.}
The author dedicates the original manuscript, project proof sources,
scripts and generated evidence to the public domain under CC0 1.0.
Reuse of dependencies follows their respective licenses.

\paragraph{Comments and Corrections.}
The author welcomes comments, questions, and suggested corrections
through the \href{https://tally.so/r/XxVr7O}{corrections form}
(\url{https://tally.so/r/XxVr7O}). Please identify the edition and the
claim or page where relevant. Released editions will be preserved,
with substantive corrections linked to the affected version.

\input{a1-spectral-appendix}

\end{document}

%% file: a1-spectral-appendix.tex
\appendix
\microtypesetup{expansion=false}
\section{Clipping and the indexed spectral gap}\label{app:clipping}

The clipping estimate below uses only simplicity and a lower bound on
all nontrivial cuts. A band is the interval between two selected sorted
values of a vertex function. Clipping the function to successive bands
allows us to sum energy bounds from those cuts. Integrating distance
to the nearest threshold is also used in the coarea argument of
Kwok, Lau, Lee, Oveis Gharan and Trevisan \cite[Proposition~3.2 in the preprint]{kwok}.
Here the ranks fix the band boundaries, and the absolute cut floor
and interior neighbour counts control each band's energy.

\begin{lemma}\label{lem:clipping}
Let \(X\) be a finite simple graph with at least two vertices.
Suppose every nontrivial cut has at least \(D_*=7m_*/16\) edges,
where \(m_*\) is a positive integer, and put
\(\ell=\lceil D_*/2\rceil\). For a function \(u:V(X)\to\mathbb R\),
write
\[
 H(u)=\sum_{v}u(v)^2,\qquad
 F(u)=\sum_{\{v,w\}\in E(X)}(u(v)-u(w))^2.
\]
If \(\sum_v\delta_vu(v)=0\), then for every vertex \(v\), with
\(Y=u(v)^2\),
\begin{equation*}\tag{H}\label{eq:clipping}
 7m_*\ell Y^2\le64 F(u)(2\ell Y+4H(u)).
\end{equation*}
\end{lemma}

\begin{proof}
First take a vertex function \(c\) with values in \([0,M]\) attaining
both endpoints, with \(M>0\). Put \(I=\{v:0<c(v)<M\}\),
\(r_*=|I|\), \(\nu(x)=\min(x,M-x)\), and
\(B=\sum_{v\in I}\nu(c(v))^2\).
Define
\[
 \Phi(x)=
 \begin{cases}
 2x^2,&0\le x\le M/2,\\
 M^2-2(M-x)^2,&M/2\le x\le M .
 \end{cases}
\]
For \(0\le t<M^2\), the vertices with \(\Phi(c(v))\le t\) define a
nontrivial cut. An edge with ordered values \(x\le y\) crosses that
cut exactly when \(\Phi(x)\le t<\Phi(y)\). Summing the lengths of
these intervals over edges gives
\[
 D_*M^2\le \sum_{\{v,w\}\in E(X)}
                   |\Phi(c(v))-\Phi(c(w))|.
\]
In the integer proof, the same equality counts integer thresholds
in the half-open intervals. Edge endpoints that tie contribute zero.

For one edge the difference is bounded by
\[
 \Phi(y)-\Phi(x)\le
 2(y-x)^2+2\mathbf 1_{\{0<x\le y<M\}}
                      \bigl(\nu(x)^2+\nu(y)^2\bigr).
\]
When \(x=0\), \(\Phi(y)\le 2y^2\) follows from
\(\Phi'(t)=4\min(t,M-t)\le4t\). Reflection treats \(y=M\).
For two interior values in the same half, the difference is at most
\(2(\nu(x)^2+\nu(y)^2)\). If they straddle \(M/2\), write
\(a=x\), \(b_*=y-x\) and \(e=M-y\). The difference equals
\(M^2-2a^2-2e^2\). The inequality
\((a+b_*+e)^2\le2b_*^2+4(a^2+e^2)\) gives the stated bound.

Simplicity bounds the number of interior neighbours of any interior
vertex by \(r_*-1\). The sum of the extra terms is therefore at
most \(2r_*B\). The singleton cut gives each interior vertex at
least \(D_*-r_*\) exterior neighbours. Each of those edges has
squared difference at least \(\nu(c(v))^2\), where \(v\) is its
unique interior endpoint. Hence \(F(c)\ge(D_*-r_*)B\).
If \(r_*<D_*/2\), then
\[
 D_*M^2\le2F(c)+2r_*B\le4F(c).
\]

Now take a nonnegative function \(f\) with minimum zero. Sort its
values with multiplicity as \(a_0\ge a_1\ge\cdots\), padding the
list with zeros. Put \(b_j=a_{j\ell}\) and stop at an index \(J_*\)
with \(b_{J_*}=0\). Clip \(f\) to each interval
\([b_{j+1},b_j]\), then subtract \(b_{j+1}\). A band of positive
width has its endpoints attained and at most \(\ell-1<D_*/2\)
strict interior vertices. The strict interiors lie at ranks
\(j\ell+1,\ldots,(j+1)\ell-1\). Tied endpoints are excluded,
and a zero-width band has zero energy.
On each edge the clipped drops,
ordered from the smaller original value to the larger one, are
nonnegative and sum to at most the full drop. The sum of their
squares is therefore at most the squared full drop. The band
bounds sum to give
\[
 D_*\sum_{j<J_*}(b_j-b_{j+1})^2\le4F(f).
\]
For each \(j\), the \(\ell\) ranks \(j\ell+1,\ldots,(j+1)\ell\)
have values at least \(b_{j+1}\). These disjoint groups give
\(\ell\sum_{j<J_*}b_{j+1}^2\le H(f)\).
Writing \(P_*=b_0\), telescope \(P_*^2\) and apply Cauchy--Schwarz:
\[
 P_*^4\le
 \Big(\sum_{j<J_*}(b_j-b_{j+1})^2\Big)
 \Big(2P_*^2+4\sum_{j<J_*}b_{j+1}^2\Big).
\]
Combining yields \(7m_*\ell P_*^4\le
64F(f)(2\ell P_*^2+4H(f))\).

All degrees are positive by the singleton cut bound. A nonzero
weighted mean-zero function has both signs. Orient its sign to make
the chosen coordinate \(u(v)\) nonnegative and take the positive
part \(f\). It attains zero, with \(P_*^2\ge Y\). The positive-part
map is 1-Lipschitz and decreases absolute values, so
\(F(f)\le F(u)\) and \(H(f)\le H(u)\).
For fixed \(H\ge0\), \(x^2/(2\ell x+4H)\) is nondecreasing for
\(x\ge0\) where the denominator is positive. Indeed, for \(0\le x\le y\)
the cross-multiplied difference is
\((y-x)(2\ell xy+4H(x+y))\ge0\).
Apply this with \(y=P_*^2\) and \(x=Y\) to obtain
\eqref{eq:clipping}. If \(Y=0\) the assertion is immediate.
\end{proof}

\paragraph{Correspondence with the integer proof.}
The band crossing and incidence charges correspond to
\texttt{BandData.levelBound} and \texttt{Incidence.graphEvidence}.
The rank and energy sums correspond to \texttt{Clip.gridClip}.
To check the passage from integer functions in Lean, write
\(W=\sum_v\delta_v>0\), \(a_n(v)=\lfloor n u(v)\rfloor\), and
\(c_n(v)=W a_n(v)-\sum_w\delta_w a_n(w)\). The integers \(c_n(v)\)
have weighted sum zero. Since \(a_n(v)/n\to u(v)\) and
\(\sum_v\delta_v u(v)=0\), one has \(c_n(v)/(nW)\to u(v)\).
The estimate is homogeneous of degree four and each side is
continuous in the finitely many coordinates. It passes to the limit
with no bound on the norm of the rounded samples. This is the transfer
used in \texttt{RealClip.centeredLimit} and \texttt{RealClip.realClip}.

\paragraph{From clipping to \eqref{eq:indexed-gap}.}
For the local graph in Section~3, take \(m_*=\lfloor2d/7\rfloor\).
Then \(D_*\le d/8\) and \(d\le3.52m_*\) for \(d\ge10^6\).
Fix \(i\ge1\) and \(t=\lambda_i\ge0.99999\). In the span of the
first \(i+1\) normalized adjacency eigenvectors, write each vector as
\((\sqrt{\delta_v}\,u(v))_v\). Imposing
\(\sum_v\delta_v u(v)=0\) leaves a space of functions of dimension
at least \(i\). For the ordinary Euclidean norm on functions,
the diagonal entries of its orthogonal projector \(P\) sum to the
dimension. Choose \(v\) with \(P_{vv}\ge i/s\) and set \(u=Pe_v\).
Since \(P^\mathsf{T}P=P\), we have
\(H(u)=e_v^\mathsf{T}P^\mathsf{T}Pe_v=P_{vv}=u(v)>0\).
Thus \(u\ne0\) and \(iH(u)\le s\,u(v)^2\).
The energy identity for the normalized Laplacian on this span gives
\[
 F(u)\le(1-t)\sum_v\delta_v u(v)^2
       \le d(1-t)H(u).
\]
Also \(\operatorname{tr}(N^2)
=\sum_v\sum_{w\sim v}1/(\delta_v\delta_w)\le s/D_*\) because
\(\delta_w\ge D_*\). Counting the first \(i+1\) eigenvalues gives
\(7m_*(i+1)t^2\le16s\), hence \(70000m_* i\le160016s\), using
\((99999/100000)^2(160016)\ge160000\).

Set \(g=3.52(1-t)\). Substituting
\(F(u)\le m_*gH(u)\) and \(H(u)\le sY/i\) in
\eqref{eq:clipping}, and cancelling \(Y^2>0\), gives
\[
 7\ell i^2\le64g s(2\ell i+4s).
\]
Since \(7m_*\le32\ell\), the coefficient satisfies
\[
 \frac{64m_*(2\ell i+4s)}{\ell s}
 \le128\frac{160016}{70000}+256\frac{32}{7}
 =1462.8864<7\cdot209.
\]
Thus \(m_* i^2\le209g s^2\). Multiplying by \(3.52\) proves
\eqref{eq:indexed-gap}, since \(209(3.52)^2=2589.5936<2600\).
The spectral audit map in the companion identifies the formal
statements for this estimate.

\section{The scalar loss estimate}\label{app:scalar}

Use \(L=\log d\ge13\), and write
\(p_L(x)=Lx^2+(L-1)x^3+x+\log(1-x)\).
The gain in \eqref{eq:scalar} is
\(A(x)=x^2(\log2+0.6(1+x))\le1.99x^2\) for \(-1\le x<1\).
Write the subtracted cost as \(C_d(x)=(2-2L-\log(1-x))_+\).
The following intervals prove \(p_L(x)+C_d(x)\ge A(x)\).

\begin{itemize}
\item For \(-1\le x\le-3/4\), use
  \(\log(2/(1-x))\le 2/(1-x)-1\le 1+x\).
  This gives \(p_L(x)\ge \log2+
  (1+x)\{Lx^2-(x^2-x+1)\}\).
  The bracket is at least \(0.06L\) since \(x^2\ge9/16\),
  \(x^2-x+1\le3\), and \(L\ge13\).
  This dominates the bound \(A(x)\le\log2+0.6(1+x)\).
\item For \(-3/4\le x\le1/2\), use
  \((1-x)^{-1}\le1+x+2x^2\) and
  \(\log(1-x)\ge1-(1-x)^{-1}\).
  Since \(L+(L-1)x\ge4\), one obtains \(p_L(x)\ge2x^2\).
\item For \(1/2\le x\le7/8\), one has
  \(\log(1-x)\ge-3\) and \(L+(L-1)x\ge19\).
  Thus \(p_L(x)\ge19x^2+x-3\ge2x^2\).
\item For \(7/8\le x\le1-1/d\), one has
  \(\log(1-x)\ge-L\), \(x^2(1+x)\ge1.4\) and \(x-x^3\ge0\).
  Hence \(p_L(x)\ge0.4L>2x^2\).
\item For \(1-1/d\le x<1\), the defining bound
  \(C_d(x)\ge2-2L-\log(1-x)\) cancels the logarithm:
  \[
    p_L(x)+C_d(x)\ge2+x-x^3-L(2-x^2-x^3).
  \]
  Here \(x-x^3\ge0\), \(2-x^2-x^3\le5(1-x)\), and
  \(L/d\le0.001\) for \(d\ge10^6\). The lower bound is at least
  \(1.995>1.99\).
\end{itemize}

The cost is exactly the one used in the finite tail estimate following
\eqref{eq:scalar}. The spectral audit map identifies its formal
statement.